\documentclass[12pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=purple,citecolor=cyan,urlcolor=magenta]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem*{remark}{Remark}
\newcommand{\N}{\mathbb{N}}
\newcommand{\sH}{\mathscr{H}}
\newcommand{\sM}{\mathscr{M}}
\newcommand{\sP}{\mathscr{P}}
\newcommand{\ad}{\operatorname{ad}}
\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}

\title[Strong convergence of $|T^n|^{1/n}$]{An elementary proof of the Haagerup--Schultz theorem\\ on the strong convergence of $|T^n|^{1/n}$}
\author{Soumyashant Nayak}
\address{Statistics and Mathematics Unit, Indian Statistical Institute, 8th Mile, Mysore Road, RVCE Post, Bengaluru, Karnataka - 560 059, India}
\email{soumyashant@isibang.ac.in}


\begin{document}
\begin{abstract}
Haagerup and Schultz showed that for every operator $T$ in a $\mathrm{II}_1$ factor, the normalized power sequence, $\{|T^n|^{\frac1n}\}_{n\in\mathbb{N}}$, converges in the strong-operator topology. Their proof relies on the Brown measure and techniques from free probability theory. We give a short and elementary proof of this result in the setting of finite von Neumann algebras. We prove a trace inequality for the operators $\log(I+|T^n|^2)$, and adapt an argument of Karlsson and Margulis about nonexpansive maps to show that the sequence, $\{\frac1n\log(I+|T^n|^2)\}_{n\in\mathbb{N}}$, converges in the strong-operator topology. The result follows by applying this to the operators $\delta^{-1}T$ for $\delta>0$, and letting $\delta\to0$. We also recover the Haagerup--Schultz description of the spectral projections of the limiting positive operator. 
\end{abstract}
\maketitle

For a bounded operator $T$ on a Hilbert space, let $|T|:=(T^*T)^{\frac12}$. We refer to the sequence, $\{|T^n|^{\frac1n}\}_{n\in\N}$, as the \emph{normalized power sequence} of $T$ (see \cite{NS}). In \cite{Nay}, it is shown that the normalized power sequence of every matrix converges in norm. Subsequently, the result was extended to compact operators in \cite{BB}, to spectral operators in \cite{NS}, and to Riesz operators in \cite{NSR}. For general bounded operators, even convergence in the strong-operator topology may fail, as shown by an example of Voiculescu (see \cite[Example 8.4]{HS}). On the other hand, Haagerup and Schultz showed that the normalized power sequence of every operator in a $\mathrm{II}_1$ factor converges in the strong-operator topology (see \cite[Theorem 8.1(a)]{HS}). In this note, we give a short and elementary proof of their result in the setting of finite von Neumann algebras.

\begin{theorem}\label{thm:main}
Let $\sM$ be a finite von Neumann algebra acting on a Hilbert space $\sH$. For every $T\in\sM$, the sequence, $\{|T^n|^{\frac1n}\}_{n\in\N}$, converges in the strong-operator topology.
\end{theorem}

For von Neumann algebras with a faithful normal tracial state, Theorem \ref{thm:main} is stated in \cite{DNZ}. In general, the normalized power sequence of $T$ need not converge in norm (see \cite{DNZ}).

The Brown measure and techniques from free probability theory play an important role in the proof given in \cite{HS}. For invertible $T$, the theorem also follows from the multiplicative ergodic theorem of Bowen, Hayes and Lin (see \cite[Section 1.9]{BHL}). The main idea in \cite{BHL} is to view the map $X\mapsto T^*XT$ as an isometry of the set of positive invertible elements of $\sM$, equipped with a nonpositively curved Riemannian metric (see \cite{AL}). This isometry extends to the metric completion, and a theorem of Karlsson and Margulis (see \cite[Theorem 2.1]{KM}) is applied to the extension.

In this spirit, we consider the maps $X\mapsto I+(T^k)^*XT^k$ for $k\in\N$, which take the set of positive invertible elements of $\sM$ into itself, even if $T$ is not invertible. Unlike in \cite{BHL}, we do not extend these maps to the completion of this set for the distance induced by the Riemannian metric. Instead, we view the operators $\log(I+|T^n|^2)$, for $n\in\N$, as vectors in the $L^2$-space associated with a trace on $\sM$, and use a simple lemma about sequences in a Hilbert space (see Lemma \ref{lem:hilbert}) in place of the theorem of Karlsson and Margulis. We also need an inequality relating the operators $\log(I+|A|^2)$, $\log(I+|B|^2)$ and $\log(I+|BA|^2)$ for $A,B\in\sM$ (see Lemma \ref{lem:mult}). Its proof makes use of a faithful normal tracial state. Such a state need not exist on a finite von Neumann algebra in general, but Lemma \ref{lem:reduction} helps us in reducing Theorem \ref{thm:main} to the case where it does.

In Proposition \ref{prop:limit}, we also recover the description of the spectral projections of the limiting positive operator given in \cite{HS}. For matrices, this gives yet another proof of the spatial version of Yamamoto's theorem (see \cite[Theorem 3.8]{Nay}).

We begin with the reduction to von Neumann algebras with a faithful normal tracial state. A finite von Neumann algebra need not have such a state. For instance, there is no faithful normal state on $\ell^\infty(\mathbb{R})$, the von Neumann algebra of all bounded functions on the set $\mathbb{R}$, since a summable family of strictly positive numbers must be countable. Nevertheless, every finite von Neumann algebra is a direct sum of von Neumann algebras with faithful normal tracial states. This is well known, and we include a proof for the sake of completeness.

\begin{lemma}\label{lem:reduction}
Let $\sM$ be a finite von Neumann algebra acting on a Hilbert space $\sH$. Then there is a family, $\{Q_\alpha\}_{\alpha\in\Gamma}$, of mutually orthogonal non-zero central projections in $\sM$ with $\sum_{\alpha\in\Gamma}Q_\alpha=I$ such that for every $\alpha\in\Gamma$, the von Neumann algebra $\sM Q_\alpha$, acting on $Q_\alpha(\sH)$, has a faithful normal tracial state.
\end{lemma}
\begin{proof}
Let $\mathscr{Z}$ denote the centre of $\sM$, and let $\Theta\colon\sM\to\mathscr{Z}$ be the centre-valued trace on $\sM$ (see \cite[Theorem 8.2.8]{KR}). Recall that $\Theta$ is an ultraweakly continuous positive linear map such that $\Theta(AB)=\Theta(BA)$, $\Theta(CA)=C\,\Theta(A)$ and $\Theta(C)=C$ for $A,B\in\sM$ and $C\in\mathscr{Z}$. Moreover, $\Theta$ is faithful, that is, if $\Theta(A^*A)=0$ for some $A\in\sM$, then $A=0$.

For a unit vector $\xi\in\sH$, let $Q_\xi$ denote the projection onto the closure of the subspace $\mathscr{Z}'\xi:=\{S\xi:S\in\mathscr{Z}'\}$, where $\mathscr{Z}'$ is the commutant of $\mathscr{Z}$. Since $\mathscr{Z}'\xi$ is invariant under the self-adjoint algebra $\mathscr{Z}'$, by the double commutant theorem, we have $Q_\xi\in\mathscr{Z}''=\mathscr{Z}$. Clearly, $Q_\xi\xi=\xi$. We claim that the map $\tau_\xi\colon\sM Q_\xi\to\mathbb{C}$ given by $\tau_\xi(A):=\langle\Theta(A)\xi,\xi\rangle$ is a faithful normal tracial state. From the properties of $\Theta$, it is clear that $\tau_\xi$ is a positive linear functional which is normal and tracial, and $\tau_\xi(Q_\xi)=\langle Q_\xi\xi,\xi\rangle=1$. To see that it is faithful, let $A\in\sM Q_\xi$ with $\tau_\xi(A^*A)=0$, and let $C:=\Theta(A^*A)^{\frac12}\in\mathscr{Z}$. Then $\norm{C\xi}^2=\tau_\xi(A^*A)=0$, whence $CS\xi=SC\xi=0$ for all $S\in\mathscr{Z}'$, that is, $CQ_\xi=0$. As $A^*A=Q_\xi A^*A$, we get $\Theta(A^*A)=Q_\xi\Theta(A^*A)=Q_\xi C^2=0$, and thus $A=0$.

By Zorn's lemma, there is a maximal family, $\{\xi_\alpha\}_{\alpha\in\Gamma}$, of unit vectors in $\sH$ for which the projections $Q_\alpha:=Q_{\xi_\alpha}$ are mutually orthogonal. Let $Q:=I-\sum_{\alpha\in\Gamma}Q_\alpha\in\mathscr{Z}$. If $Q\ne0$, then for a unit vector $\xi$ in the range of $Q$, we have $S\xi=SQ\xi=QS\xi$ for all $S\in\mathscr{Z}'$, whence $Q_\xi\le Q$. Thus $Q_\xi$ is orthogonal to $Q_\alpha$ for every $\alpha\in\Gamma$, contradicting the maximality of the family. We conclude that $\sum_{\alpha\in\Gamma}Q_\alpha=I$.
\end{proof}

Let $\sM$ and $\{Q_\alpha\}_{\alpha\in\Gamma}$ be as in Lemma \ref{lem:reduction}, and let $T\in\sM$. We show that if Theorem \ref{thm:main} holds for $\sM Q_\alpha$ for every $\alpha\in\Gamma$, then it holds for $\sM$. Let $A_n:=|T^n|^{\frac1n}$ for $n\in\N$, and let $T_\alpha\in\sM Q_\alpha$ denote the restriction of $T$ to $Q_\alpha(\sH)$. Since $Q_\alpha$ commutes with $T$ and $T^*$, the restriction of $|T^n|^2=(T^n)^*T^n$ to $Q_\alpha(\sH)$ is $|T_\alpha^n|^2$. Approximating the function $t\mapsto t^{\frac1{2n}}$ uniformly by polynomials on $[0,\norm{T}^{2n}]$, we see that $A_n$ commutes with $Q_\alpha$, and its restriction to $Q_\alpha(\sH)$ is $|T_\alpha^n|^{\frac1n}$. Thus, by our assumption, the sequence, $\{A_n\eta\}_{n\in\N}$, converges for every $\eta\in Q_\alpha(\sH)$ and $\alpha\in\Gamma$, and by linearity, for every $\eta$ in the linear span of the subspaces $Q_\alpha(\sH)$, $\alpha\in\Gamma$. This linear span is dense in $\sH$, as $\sum_{\alpha\in\Gamma}Q_\alpha=I$. Note that $\norm{A_n}=\norm{T^n}^{\frac1n}\le\norm T$ for all $n\in\N$. For $\xi\in\sH$ and $\varepsilon>0$, choosing $\eta$ in the above linear span with $\norm{\xi-\eta}\le\varepsilon$, we have
\[
\norm{A_n\xi-A_m\xi}\le\norm{A_n(\xi-\eta)}+\norm{A_n\eta-A_m\eta}+\norm{A_m(\eta-\xi)}\le2\varepsilon\norm T+\norm{A_n\eta-A_m\eta}
\]
for all $m,n\in\N$, whence $\limsup_{m,n\to\infty}\norm{A_n\xi-A_m\xi}\le2\varepsilon\norm T$. Since $\varepsilon>0$ is arbitrary, $\{A_n\xi\}_{n\in\N}$ is a Cauchy sequence for every $\xi\in\sH$, that is, the normalized power sequence of $T$ converges in the strong-operator topology.

In view of the above discussion, it suffices to prove Theorem \ref{thm:main} for von Neumann algebras with a faithful normal tracial state. Thus, for the rest of this note, unless stated otherwise, $\sM$ denotes a von Neumann algebra acting on $\sH$, with a faithful normal tracial state $\tau$. Let $\norm{A}_2:=\tau(A^*A)^{\frac12}$ for $A\in\sM$, and let $L^2(\sM,\tau)$ denote the Hilbert space obtained by completing $\sM$ with respect to the norm $\norm\cdot_2$.

Let $\sP$ denote the set of positive invertible elements of $\sM$, and let $T\in\sM$. When $T$ is invertible, the sequence, $\{|T^n|^2\}_{n\ge0}$, is the orbit of $I$ under the map $X\mapsto T^*XT$ on $\sP$. In general, $|T^n|^2$ need not be invertible, so we consider the sequence, $\{Y_n\}_{n\in\N}$, in $\sP$ instead, where $Y_n:=I+|T^n|^2$. For $n>k\ge1$, the map $X\mapsto I+(T^k)^*XT^k$ on $\sP$ takes $I$ to $Y_k$, and $Y_{n-k}$ to $Y_n+|T^k|^2$, which dominates $Y_n$ (cf.\ the proof of Lemma \ref{lem:mult}). As this map is nonexpansive for a suitable distance on $\sP$ (see the Remark at the end), the distance between $Y_k$ and $Y_n+|T^k|^2$ is at most the distance between $I$ and $Y_{n-k}$. Our main goal is to show that the sequence, $\{\frac1n\log Y_n\}_{n\in\N}$, converges in $L^2(\sM,\tau)$ (see Proposition \ref{prop:log}).

The limit of the sequence, $\{\frac1n\log Y_n\}_{n\in\N}$, does not determine the limit of the normalized power sequence of $T$. For instance, if $T=tI$ for some $t\in\mathbb{C}$ with $|t|\le1$, then the former is $0$, whereas the latter is $|t|I$. Roughly speaking, adding $I$ to $|T^n|^2$ hides the part of $|T^n|^{\frac1n}$ below $1$; for $\delta^{-1}T$, this threshold is lowered to $\delta$. For this reason, we apply Proposition \ref{prop:log} to $\delta^{-1}T$ for every $\delta>0$ (as opposed to just $T$), and let $\delta\to0$ at the end.

Note that for $A,B,C\in\sM$, we have $\norm{ABC}_2\le\norm A\,\norm B_2\,\norm C$. We freely use the following standard facts:
\begin{enumerate}[label=(\roman*)]
\item A norm-bounded sequence in $\sM$ which is Cauchy for $\norm\cdot_2$ converges in the strong-operator topology. When $\sM$ acts on $L^2(\sM,\tau)$ by left multiplication, this follows from the inequality $\norm{AB}_2\le\norm A_2\,\norm B$, as $\sM$ is dense in $L^2(\sM,\tau)$. The general case follows, since the strong-operator topology coincides with the ultrastrong topology on norm-bounded subsets of $\sM$, and the latter does not depend on the choice of faithful normal representation of $\sM$.
\item Let $f$ be a continuous function on a compact interval $J\subset\mathbb{R}$, and let $\{B_n\}_{n\in\N}$ be a sequence of self-adjoint operators on a Hilbert space with spectra in $J$. If $B_n\to B$ in the strong-operator topology, then $f(B_n)\to f(B)$ in the strong-operator topology. This is clear for polynomials, and the general case follows by approximating $f$ uniformly by polynomials on $J$.
\item The logarithm is operator monotone on $(0,\infty)$.
\end{enumerate}

Next we compare the length of a path in $\sP$ with the $\norm\cdot_2$-distance between the logarithms of its endpoints. By a path in $\sP$, we mean a map from $[0,1]$ to $\sP$ which is continuously differentiable in norm. For a path $W$ in $\sP$ with derivative $\dot W$, let $v(W):=W^{-\frac12}\dot WW^{-\frac12}$. Note that $\norm{v(W)}_2$ is the speed of $W$ in the Riemannian metric on $\sP$ given by $\langle A,B\rangle_X:=\tau(X^{-1}AX^{-1}B)$ for $X\in\sP$ and self-adjoint $A,B\in\sM$ (see \cite{AL}). Thus the length of $W$ in this metric is $\int_0^1\norm{v(W)}_2\,dt$.

By the holomorphic functional calculus, the map $H:=\log W$ is also continuously differentiable in norm. At each point of $[0,1]$, let $\ad_H$ denote the map $A\mapsto HA-AH$ on $L^2(\sM,\tau)$. Since left and right multiplication by $H$ are commuting self-adjoint operators on $L^2(\sM,\tau)$, the operator $\ad_H$ is self-adjoint, and $e^{u\ad_H}(A)=e^{uH}Ae^{-uH}$ for $A\in\sM$ and $u\in\mathbb{R}$. By Duhamel's formula, we have $\dot W=\int_0^1e^{sH}\dot He^{(1-s)H}\,ds$. Let $\varphi(x):=\int_{-\frac12}^{\frac12}e^{ux}\,du$ for $x\in\mathbb{R}$. Substituting $u=s-\frac12$, we get
\[
v(W)=\int_{-\frac12}^{\frac12}e^{uH}\dot He^{-uH}\,du=\varphi(\ad_H)(\dot H).
\]
Since $\varphi(x)=\int_{-\frac12}^{\frac12}\cosh(ux)\,du\ge1$ for $x\in\mathbb{R}$, we have $\varphi(\ad_H)^2\ge I$, whence
\begin{equation}\label{eqn:log}
\norm{\dot H}_2^2\le\langle\varphi(\ad_H)^2\dot H,\dot H\rangle=\norm{v(W)}_2^2.
\end{equation}
This is the infinitesimal form of the exponential metric increasing property (see \cite{Bha}, \cite{AL}).

\begin{lemma}\label{lem:mult}
Let $\sM$ be a von Neumann algebra with a faithful normal tracial state $\tau$, and let $\norm{A}_2:=\tau(A^*A)^{\frac12}$ for $A\in\sM$. Let $\Lambda\colon\sM\to\sM$ be the map given by $\Lambda(A):=\log(I+|A|^2)$. Then for $A,B\in\sM$, we have
\[
\tau\big(\Lambda(BA)(\Lambda(BA)-\Lambda(A))\big)\le\norm{\Lambda(BA)}_2\,\norm{\Lambda(B)}_2.
\]
\end{lemma}
\begin{proof}
Let $X:=I+|B|^2$, and consider the path $W(t):=I+A^*X^tA$ in $\sP$ from $I+|A|^2$ to $I+|A|^2+|BA|^2$. Note that $\dot W=A^*X^{\frac t2}(\log X)X^{\frac t2}A$, whence $v(W)=V^*(\log X)V$, where $V:=X^{\frac t2}AW^{-\frac12}$. Since $V^*V=I-W^{-1}\le I$, we have $\norm V\le1$, and hence $\norm{v(W)}_2\le\norm{\log X}_2=\norm{\Lambda(B)}_2$ at every point of $[0,1]$. Let $G:=\log W(1)$. As $\log W(0)=\Lambda(A)$, using (\ref{eqn:log}), we get
\[
\norm{G-\Lambda(A)}_2\le\int_0^1\norm{v(W)}_2\,dt\le\norm{\Lambda(B)}_2.
\]
Let $C:=\Lambda(BA)$. Since $W(1)\ge I+|BA|^2$, and the logarithm is operator monotone, we have $0\le C\le G$. Thus $\tau(C(G-C))=\tau(C^{\frac12}(G-C)C^{\frac12})\ge0$, and by the Cauchy--Schwarz inequality, it follows that
\[
\tau\big(C(C-\Lambda(A))\big)\le\tau\big(C(G-\Lambda(A))\big)\le\norm C_2\,\norm{G-\Lambda(A)}_2\le\norm C_2\,\norm{\Lambda(B)}_2.\qedhere
\]
\end{proof}

The next lemma is tailored to the inequality in Lemma \ref{lem:mult}, which we shall use with $A=T^k$ and $B=T^{n-k}$.

\begin{lemma}\label{lem:hilbert}
Let $\{h_n\}_{n\in\N}$ be a sequence of vectors in a Hilbert space such that
\[
\operatorname{Re}\langle h_n,h_n-h_k\rangle\le\norm{h_n}\,\norm{h_{n-k}}\quad\text{for }n>k\ge1.
\]
Then the sequence, $\{\frac1nh_n\}_{n\in\N}$, converges in norm.
\end{lemma}
\begin{proof}
Let $a_n:=\norm{h_n}$ for $n\in\N$. By the hypothesis, we have
\begin{equation}\label{eqn:inner}
\operatorname{Re}\langle h_n,h_k\rangle\ge a_n(a_n-a_{n-k})\quad\text{for }n>k\ge1.
\end{equation}
Since $\operatorname{Re}\langle h_n,h_k\rangle\le a_na_k$, it follows that $a_n\le a_k+a_{n-k}$ for $n>k\ge1$ (this is clear if $a_n=0$). In particular, $a_n\le na_1$ for all $n\in\N$, whence $\ell:=\limsup_{n\to\infty}\frac1na_n$ is finite. If $\ell=0$, then $\frac1nh_n\to0$, so we may assume that $\ell>0$.

We claim that $\norm{\frac1kh_k+\frac1mh_m}\ge2\ell$ for all $k,m\in\N$. To this end, let $k,m\in\N$, and let $0<c<\ell$. Let $\mu$ be the largest of $0$ and the numbers $a_j-cj$ for $1\le j\le\max\{k,m\}$. Since $c<\ell$, the sequence, $\{a_n-cn\}_{n\in\N}$, is unbounded above, so there is a smallest $n\in\N$ with $a_n-cn>\mu$. Clearly, $n>\max\{k,m\}$ and $a_n>0$. By the minimality of $n$, we have $a_j-cj\le\mu<a_n-cn$ for $1\le j<n$. Taking $j=n-k$ and $j=n-m$, we see that $a_n-a_{n-k}\ge ck$ and $a_n-a_{n-m}\ge cm$. Using the Cauchy--Schwarz inequality and (\ref{eqn:inner}), we have
\[
a_n\,\norm[\Big]{\frac{h_k}k+\frac{h_m}m}\ge\operatorname{Re}\Big\langle h_n,\frac{h_k}k+\frac{h_m}m\Big\rangle\ge a_n\Big(\frac{a_n-a_{n-k}}k+\frac{a_n-a_{n-m}}m\Big)\ge2c\,a_n.
\]
Dividing by $a_n$, and letting $c\to\ell$, we get the claim. From the parallelogram identity, it follows that
\[
\limsup_{k,m\to\infty}\norm[\Big]{\frac{h_k}k-\frac{h_m}m}^2\le\limsup_{k,m\to\infty}\Big(\frac{2a_k^2}{k^2}+\frac{2a_m^2}{m^2}\Big)-4\ell^2\le0.
\]
Thus $\{\frac1nh_n\}_{n\in\N}$ is a Cauchy sequence, and the assertion follows.
\end{proof}

\begin{proposition}\label{prop:log}
Let $\sM$ and $\tau$ be as in Lemma \ref{lem:mult}. For $T\in\sM$ and $n\in\N$, let $Y_n:=I+|T^n|^2$. Then the sequence, $\{\frac1n\log Y_n\}_{n\in\N}$, converges in $L^2(\sM,\tau)$, and in the strong-operator topology.
\end{proposition}
\begin{proof}
Let $h_n:=\log Y_n$ for $n\in\N$, and note that $h_n=\Lambda(T^n)$ in the notation of Lemma \ref{lem:mult}. For $n>k\ge1$, using Lemma \ref{lem:mult} with $A=T^k$ and $B=T^{n-k}$, we get
\[
\tau(h_n(h_n-h_k))\le\norm{h_n}_2\,\norm{h_{n-k}}_2.
\]
Thus the convergence in $L^2(\sM,\tau)$ follows by applying Lemma \ref{lem:hilbert} to $\{h_n\}_{n\in\N}$. Since $I\le Y_n\le2\max\{1,\norm T\}^{2n}I$ for all $n\in\N$, the sequence, $\{\frac1n\log Y_n\}_{n\in\N}$, is norm-bounded, and hence it also converges in the strong-operator topology by fact (i).
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:main}]
By Lemma \ref{lem:reduction} and the discussion following it, we may assume that $\sM$ has a faithful normal tracial state $\tau$. Let $A_n:=|T^n|^{\frac1n}$, and let $\delta>0$. Applying Proposition \ref{prop:log} to $\delta^{-1}T$, we see that the sequence, $\{L_n\}_{n\in\N}$, converges in the strong-operator topology, where
\[
L_n:=(\log\delta)I+\frac1{2n}\log\big(I+\delta^{-2n}|T^n|^2\big)=\frac1{2n}\log\big(\delta^{2n}I+A_n^{2n}\big).
\]
Since $\max\{\delta,t\}\le(\delta^{2n}+t^{2n})^{\frac1{2n}}\le t+\delta$ for $t\ge0$, using the functional calculus for $A_n$, we have
\[
\delta I\le e^{L_n}\le(\norm T+\delta)I\quad\text{and}\quad0\le e^{L_n}-A_n\le\delta I.
\]
Thus the spectra of the operators $L_n$ lie in a fixed compact interval, and by fact (ii), the sequence, $\{e^{L_n}\}_{n\in\N}$, converges in the strong-operator topology. As $\norm{A_n-e^{L_n}}\le\delta$ for all $n\in\N$, it follows that
\[
\limsup_{m,n\to\infty}\norm{A_n\xi-A_m\xi}\le2\delta\norm\xi\quad\text{for every }\xi\in\sH.
\]
Since $\delta>0$ is arbitrary, $\{A_n\xi\}_{n\in\N}$ is a Cauchy sequence for every $\xi\in\sH$, and the assertion follows.
\end{proof}

Next we describe the limiting positive operator in terms of the subspaces introduced by Haagerup and Schultz in \cite[Section 3]{HS}.

\begin{proposition}\label{prop:limit}
Let $T$ be a bounded operator on a Hilbert space $\sH$ such that the sequence, $\{|T^n|^{\frac1n}\}_{n\in\N}$, converges to $A$ in the strong-operator topology. For $r\ge0$, let $E(T,r)$ be the set of vectors $\xi\in\sH$ for which there is a sequence, $\{\xi_n\}_{n\in\N}$, in $\sH$ with $\xi_n\to\xi$ and $\limsup_{n\to\infty}\norm{T^n\xi_n}^{\frac1n}\le r$. Then the spectral projection of $A$ corresponding to the interval $[0,r]$ is the projection onto $E(T,r)$. In particular, $E(T,r)$ is a closed subspace of $\sH$.
\end{proposition}
\begin{proof}
Let $A_n:=|T^n|^{\frac1n}$, and note that $\norm{T^n\eta}=\norm{A_n^n\eta}$ for $\eta\in\sH$. Let $P$ denote the spectral projection of $A$ corresponding to $[0,r]$. As the spectral projections of $A_n$ corresponding to $[0,r]$ need not converge to $P$, we work with continuous functions instead. For $\varepsilon>0$, let $f_\varepsilon\colon[0,\infty)\to[0,1]$ be a continuous function which is equal to $1$ on $[0,r+\varepsilon]$, and vanishes on $[r+2\varepsilon,\infty)$. As $\{A_n\}_{n\in\N}$ is norm-bounded, it follows from fact (ii) that $f_\varepsilon(A_n)\to f_\varepsilon(A)$ in the strong-operator topology.

Let $\xi$ be a vector in the range of $P$. Then $f_\varepsilon(A_n)\xi\to f_\varepsilon(A)\xi=\xi$, and $\norm{T^nf_\varepsilon(A_n)\xi}=\norm{A_n^nf_\varepsilon(A_n)\xi}\le(r+2\varepsilon)^n\norm\xi$ for all $n\in\N$. To let $\varepsilon\to0$ as $n\to\infty$, choose positive integers $N_1<N_2<\cdots$ such that $\norm{f_{1/j}(A_n)\xi-\xi}\le\frac1j$ for $n\ge N_j$. Let $\xi_n:=f_{1/j}(A_n)\xi$ for $N_j\le n<N_{j+1}$, and $\xi_n:=0$ for $n<N_1$. Then $\xi_n\to\xi$ and $\limsup_{n\to\infty}\norm{T^n\xi_n}^{\frac1n}\le r$, that is, $\xi\in E(T,r)$.

Conversely, let $\xi\in E(T,r)$, and let $\{\xi_n\}_{n\in\N}$ be a sequence as in the definition of $E(T,r)$. Since $0\le1-f_\varepsilon(t)\le(r+\varepsilon)^{-n}t^n$ for $t\ge0$, we have
\[
\norm{(I-f_\varepsilon(A_n))\xi_n}\le(r+\varepsilon)^{-n}\norm{T^n\xi_n}\to0\quad\text{as }n\to\infty.
\]
As $(I-f_\varepsilon(A_n))\xi_n\to(I-f_\varepsilon(A))\xi$, it follows that $f_\varepsilon(A)\xi=\xi$ for all $\varepsilon>0$. Since $f_\varepsilon$ vanishes on $[r+2\varepsilon,\infty)$, the vector $\xi$ is in the range of the spectral projection of $A$ corresponding to $[0,r+2\varepsilon)$ for all $\varepsilon>0$, whence $P\xi=\xi$.
\end{proof}

Proposition \ref{prop:limit} also yields hyperinvariant subspaces. Let $T$ and $A$ be as in the proposition, and let $S$ be a bounded operator on $\sH$ which commutes with $T$. Then $\norm{T^nS\eta}\le\norm S\,\norm{T^n\eta}$ for $\eta\in\sH$, whence $E(T,r)$ is invariant under $S$ for every $r\ge0$. Thus, if $A$ is not a scalar multiple of $I$, then $T$ has a nontrivial closed hyperinvariant subspace, namely $E(T,r)$ for any $r$ lying strictly between two points in the spectrum of $A$.

Finally, we consider the matrix algebra $M_m(\mathbb{C})$, on which the strong-operator topology coincides with the norm topology. By Theorem \ref{thm:main}, the normalized power sequence of every matrix in $M_m(\mathbb{C})$ converges in norm, and we use Proposition \ref{prop:limit} to recover the explicit description of the limit given in \cite[Theorem 3.8]{Nay}.

Let $T\in M_m(\mathbb{C})$. For $r\ge0$, let $K_r$ denote the span of the generalized eigenvectors of $T$ corresponding to eigenvalues of modulus at most $r$. Applying the spectral radius formula to the restriction of $T$ to $K_r$, we see that $K_r\subseteq E(T,r)$ (take $\xi_n=\xi$ for all $n$). To prove the reverse inclusion, we may assume that $K_r\ne\mathbb{C}^m$. Let $\pi\colon\mathbb{C}^m\to\mathbb{C}^m/K_r$ be the quotient map, and let $\widetilde T$ be the operator on $\mathbb{C}^m/K_r$ induced by $T$. Since the eigenvalues of $\widetilde T$ have modulus greater than $r$, the spectral radius formula for $\widetilde T^{-1}$ yields constants $s>r$ and $c>0$ such that $\norm{\widetilde T^{-n}}\le cs^{-n}$ for all $n\in\N$. Let $\xi\in E(T,r)$, and let $\{\xi_n\}_{n\in\N}$ be a sequence as in the definition of $E(T,r)$. Then we have
\[
\norm{\pi\xi_n}=\norm{\widetilde T^{-n}\pi T^n\xi_n}\le cs^{-n}\norm{T^n\xi_n}\to0\quad\text{as }n\to\infty,
\]
whence $\pi\xi=0$, that is, $\xi\in K_r$. Thus $E(T,r)=K_r$.

Let $r_1<\cdots<r_k$ be the distinct moduli of the eigenvalues of $T$, let $P_0:=0$, and for $1\le j\le k$, let $P_j$ denote the projection onto $K_{r_j}$. By Proposition \ref{prop:limit}, the limit of the normalized power sequence of $T$ is given by $\sum_{j=1}^kr_j(P_j-P_{j-1})$.

\begin{remark}
For $A\in\sM$, let $F_A\colon\sP\to\sP$ be the map given by $F_A(X):=I+A^*XA$. For $X_0,X_1\in\sP$, let $d(X_0,X_1)$ denote the infimum of the lengths, $\int_0^1\norm{v(W)}_2\,dt$, of paths $W$ in $\sP$ from $X_0$ to $X_1$, that is, $d$ is the distance on $\sP$ induced by the Riemannian metric, $\langle\cdot,\cdot\rangle_X$, defined before (\ref{eqn:log}). As in the proof of Lemma \ref{lem:mult}, it can be shown that $F_A$ is nonexpansive for $d$. Since the completion of $\sP$ is a $\mathrm{CAT}(0)$ space (see \cite[Theorem 1.2]{BHL}), the theorem of Karlsson and Margulis may also be applied to the extension of $F_T$ to this completion. This would describe the asymptotic behaviour of the orbit of $I$ under $F_T$, that is, the sequence, $\{\sum_{j=0}^n|T^j|^2\}_{n\ge0}$, which would then have to be compared with $\{Y_n\}_{n\in\N}$. In the proof of Lemma \ref{lem:mult} with $A=T^k$ and $B=T^{n-k}$, the path $W$ is the image of the path $t\mapsto Y_{n-k}^t$ under $F_{T^k}$. As we use the maps $F_{T^k}$ for all $k\in\N$ (as opposed to the iterates of $F_T$), we work with $Y_n$ directly, and no such comparison is needed. Our proof of Lemma \ref{lem:hilbert} is an adaptation of the argument of Karlsson and Margulis (for the choice of $n$, cf.\ \cite[Proposition 4.2]{KM}).

By the Cauchy--Schwarz inequality, the hypothesis of Lemma \ref{lem:hilbert} holds if $\norm{h_n-h_k}\le\norm{h_{n-k}}$ for $n>k\ge1$. This stronger condition need not hold for $h_n=\log Y_n$; for instance, it fails for $T=\frac12I$, $n=3$ and $k=1$. For orbits of nonexpansive maps on a Hilbert space, the analogue of Lemma \ref{lem:hilbert} is due to Pazy \cite{Paz} (see also \cite{KN} for Banach spaces). It is worth pointing out that Lemma \ref{lem:mult} does not tell us whether the sequence, $\{\log Y_n\}_{n\in\N}$, is such an orbit, and hence we cannot apply Pazy's result directly.
\end{remark}

\subsection*{Acknowledgement of AI assistance}
It has long been the author's conviction that the Haagerup--Schultz theorem must have an elementary proof, and this led him to investigate the matter with the help of ChatGPT (GPT-6.3 Astra). The core ideas in the proof of Theorem \ref{thm:main} were supplied by ChatGPT. The author has verified the proofs, made several refinements, and contributed Proposition \ref{prop:limit}.

\end{document}